\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[a4paper,margin=25mm,includeheadfoot]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{linktoc=all}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\DeclareMathOperator{\lcm}{lcm}
\title{Matroid Partition, Optimal PIR Matrices, and Principal Load Layers}
\author{Skander Jeddi}
\date{January 1, 2027}
\begin{document}
\begin{abstract}
We derive a uniform and heterogeneous theory of binary matrices for private information retrieval (PIR) from the classical matroid partition theorem. For a linear code of length \(n\), dimension \(k>0\), and generalized Hamming weights \(d_s\), the least ratio of column weight to row count among PIR matrices is exactly \(\max_{1\le s\le k}s/d_s\). In particular, the ratio \(k/n\) is attainable precisely under the generalized-weight condition in the printed 2018 and 2019 MDS-PIR matrix conjectures. These statements concern the combinatorial matrices, rather than a capacity converse for arbitrary retrieval protocols. We obtain a polynomial-time construction with minimum row period and a cut certificate, without computing the individual generalized weights. We then derive canonical contraction layers, the classical majorization-minimal basis load and show its exact common row period and compressed realization, even when that period is superpolynomial. Finally, heterogeneous exact-quota conditions give a criterion and reduced row counts for the mixed matrix in the published colluding-node PIR construction (Protocol~3). The underlying partition and principal partition results are classical; the emphasis here is their direct application to these particular matrix and scheduling questions.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction and conventions}
Let \(E=[n]\), let \(C\subseteq\mathbb F_q^E\) be a linear code of dimension \(k\), and let \(M\) be its column matroid: for a full-row-rank generator matrix \(G\), \(r_M(A)\) is the rank of the columns indexed by \(A\). An information set is a basis of \(M\). A PIR matrix, in the sense used in \cite{lin18,kumar19,lin19}, is a binary matrix with \(b\ge1\) rows, constant column weight \(a\), and each row support containing an information set. Repeated rows are allowed. Its ratio is \(a/b\). We allow \(0\le a\le b\) in the general matroid formulations; positive-rank codes necessarily have \(a>0\). The definition does not prescribe equal row sizes unless their average equals the rank.

The 2018 conference paper \cite[Conjecture~1]{lin18} and its expanded 2019 journal version \cite[Conjecture~1]{kumar19} assert that an MDS-PIR capacity-achieving matrix exists if and only if \(d_s\ge ns/k\) for each \(1\le s\le k\). The name of this matrix means its ratio is \(k/n\). A separate 2019 code-decomposition paper \cite[Conjecture~1]{lin19} predicts that the optimum ratio of a PIR matrix equals \(\max_s s/d_s\). We give direct proofs of these printed statements via Edmonds' classical matroid partition theorem \cite{edmonds,edmondsfulkerson}. Their equivalence to uniform matroid density is closely related to the base-polytope characterization in \cite{devriendt}. We do not assert historical priority for these deductions.

Our other results address exact row periods, constructive scheduling, canonical load layers, and mixtures of different row matroids. They use principal partition theory \cite{fujishige} and matroid union. We supply the relevant arguments rather than treating those theories as new. Throughout, rank zero is allowed for abstract matroids; all sets and schedules are finite. A basis of a rank-zero matroid is the empty set.

\section{Heterogeneous exact quotas}
For a matroid \(M\), write \(r(A)=r_M(A)\) and
\[
 f_M(A)=r(E)-r(E\setminus A).
\]
Thus \(f_M(A)\) is the smallest number of elements of \(A\) in any basis. For a dual matroid \(M^*\) the rank formula is \(r_{M^*}(A)=|A|-f_M(A)\). Indeed, complements of bases are dual bases, and a basis can meet \(E\setminus A\) in exactly \(r(E\setminus A)\) elements by extension of a basis of that restriction.

\begin{lemma}[Matroid partition {\cite{edmonds,edmondsfulkerson}}]\label{lem:partition}
For matroids \(M_1,\ldots,M_b\) on a common finite ground set \(X\), a partition \(X=I_1\sqcup\cdots\sqcup I_b\) with \(I_i\) independent in \(M_i\) exists precisely when
\[
 |T|\le\sum_{i=1}^{b}r_i(T)\qquad(T\subseteq X).
\]
A partition or a violating set is obtainable in polynomially many rank-oracle queries.
\end{lemma}
\begin{proof}
Necessity follows by intersecting the parts with \(T\). For sufficiency, begin with disjoint independent sets \(I_i\). From an unassigned element \(x_0\), use the directed graph whose arcs \(x\to y\) are the exchanges \(y\in I_i,\ x\notin I_i,\ I_i-y+x\) independent for some \(i\). A terminal vertex \(x\) is one for which \(I_i+x\) is independent and \(x\notin I_i\) for some \(i\). Choose a shortest path \(x_0,\ldots,x_\ell\) to a terminal if possible. First insert the last vertex into a terminal class, then apply the indicated exchanges backwards.

Here is why the reverse exchanges are valid even if the same class occurs several times. For an arc \(x_j\to x_{j+1}\) in class \(i\), \(x_j\) was not initially terminal and hence has a unique fundamental circuit in \(I_i+x_j\), containing \(x_{j+1}\). No element \(x_{a+1}\) removed by a later exchange in this class, \(a>j\), belongs to the circuit: otherwise the corresponding arc is a shortcut in the chosen shortest path. So the circuit survives the later exchanges, which by induction leave independent classes. The same circuit is the unique circuit on inserting \(x_j\) into the current class, and removing \(x_{j+1}\) restores independence. The path has distinct vertices, and at completion each path vertex is assigned only once, while \(x_0\) has gained a class. Temporary duplicate membership during this reverse operation does not affect the circuit argument.

If no terminal is reachable, let \(T\) be the reachable set. Every \(x\in T\setminus I_i\) is spanned by \(I_i\cap T\), since its fundamental circuit in \(I_i+x\) consists of \(x\) and reachable exchange neighbors (a loop is included in this argument). Thus \(r_i(T)=|I_i\cap T|\). Because \(T\) contains the unassigned \(x_0\), disjointness gives \(\sum_i r_i(T)<|T|\). This is a certificate of impossibility. Each augmentation assigns one extra element. Rebuilding the graph and testing its arcs takes at most \(O(b|X|+|X|^2)\) rank queries, and there are at most \(|X|\) successful augmentations.
\end{proof}

\begin{theorem}[Exact-quota criterion]\label{thm:quota}
Let \(M_1,\ldots,M_b\) be matroids on \(E\). For each \(e\in E\), prescribe an integer \(q_e\) with \(0\le q_e\le b\). Put \(q(A)=\sum_{e\in A}q_e\).
\begin{enumerate}
\item Independent sets \(I_i\) of \(M_i\) with exactly \(q_e\) occurrences of each \(e\) exist if and only if
\[
 q(A)\le\sum_i r_i(A)\quad(A\subseteq E).
\]
\item Spanning sets \(S_i\) of \(M_i\) with exactly \(q_e\) occurrences exist if and only if
\[
 q(A)\ge\sum_i f_{M_i}(A)\quad(A\subseteq E).
\]
\item If \(q(E)=\sum_i r_i(E)\), either test is a criterion for bases; the two tests are then equivalent.
\end{enumerate}
In each case a schedule or a violating cut can be constructed by a polynomial number of rank queries in \(n\) and \(b\).
\end{theorem}
\begin{proof}
For part~1, replace \(e\) by \(q_e\) labelled parallel copies and equip the resulting clone ground set with the parallel extension of each matroid. Copies of loops remain loops. Its rank on any subset \(T\) equals \(r_i(A_T)\), where \(A_T\) consists of the labels present in \(T\). In particular \(|T|\le q(A_T)\), so the stated inequalities imply Lemma~\ref{lem:partition}; conversely, apply its necessary inequalities to all copies labelled in \(A\), or simply intersect the scheduled independent sets with \(A\). Each independent clone part projects injectively onto an independent set. A violating clone cut projects to an original violating cut. For part~2, complements of spanning sets are dual-independent, and their quotas are \(b-q_e\). Substituting \(r_i^*(A)=|A|-f_{M_i}(A)\) in part~1 gives the assertion. Finally each spanning row has size at least its rank, each independent row at most its rank; equality of the total forces equality row by row. The same equality converts the upper cut bounds into lower ones by taking complements.
\end{proof}

\section{Optimal uniform PIR matrices}
\begin{theorem}[Uniform ratio and minimum period]\label{thm:ratio}
For a matroid \(M\) on a nonempty \(E\), define
\[
 \tau(M)=\max_{\varnothing\ne A\subseteq E}\frac{f_M(A)}{|A|}
       =1-\min_{\varnothing\ne A\subseteq E}\frac{r_{M^*}(A)}{|A|}.
\]
For integers \(b\ge1\) and \(0\le a\le b\), a \(b\)-row spanning matrix of constant column weight \(a\) exists if and only if \(a/b\ge\tau(M)\). In particular, if \(\tau(M)=a_0/b_0\) in lowest terms, \(b_0\le n\), the optimal ratio is attained with \(b_0\) rows, and its attainable row counts are exactly the positive multiples of \(b_0\).
\end{theorem}
\begin{proof}
Use Theorem~\ref{thm:quota} with all \(M_i=M\) and \(q_e=a\). The lower cut inequalities become \(a|A|\ge b f_M(A)\). The maximum is a quotient of integers with denominator at most \(n\), so its reduced denominator is at most \(n\). The theorem supplies equality at that reduced quotient. Any other equality representation \(a/b=a_0/b_0\) requires \(b_0\mid b\), and repetition supplies every such multiple.
\end{proof}

For a rank-\(k>0\) linear code, write \(d_s\) for the least support size of an \(s\)-dimensional subcode. The shortened subcode supported in \(A\) is the image under \(u\mapsto uG\) of the kernel of \(u\mapsto uG_{E\setminus A}\). Full row rank gives its dimension \(f_M(A)\). Consequently
\begin{equation}\label{eq:ghw}
 d_s=\min\{|A|:f_M(A)\ge s\}.
\end{equation}
\begin{corollary}[The printed PIR matrix criteria]\label{cor:pir}
For \(1\le k\le n\),
\[
 \min\{a/b:\text{a PIR matrix for }C\}
 =\max_{1\le s\le k}\frac{s}{d_s}.
\]
A PIR matrix of ratio \(k/n\) exists if and only if \(d_s\ge ns/k\) for all \(s\). Equivalently, \(r_M(A)\ge (k/n)|A|\) for all \(A\subseteq E\).
\end{corollary}
\begin{proof}
If \(f_M(A)=s>0\), equation~\eqref{eq:ghw} gives \(|A|\ge d_s\). Conversely, a minimizing set in \eqref{eq:ghw} gives \(f_M(A)/|A|\ge s/d_s\). Cuts with \(f_M(A)=0\) cannot maximize the density, since \(f_M(E)/n=k/n>0\). Hence the two maxima coincide. The set \(A=E\) gives \(\tau(M)\ge k/n\); equality is exactly the generalized-weight condition. The equivalent rank inequalities follow from \(f_M(E\setminus A)=k-r_M(A)\). At equality all rows are bases, since their total size is \(bk\).
\end{proof}
This proves the two ratio statements of \cite{lin18,kumar19,lin19} at the level of matrices. It does not derive a converse for arbitrary PIR protocols or identify the capacity of an arbitrary storage code. In particular the matrix optimum is not asserted to be a universal bound on rates of protocols outside those constructions.

\begin{proposition}[Construction and certificates]
For an explicit generator matrix, an optimal PIR matrix, its minimum positive row count, and a tight cut certifying its ratio can be computed without enumerating generalized Hamming weights in polynomial time.
\end{proposition}
\begin{proof}
Sort the distinct candidates \(a/b\) with \(0\le a\le b\le n\), using exact integer comparisons. By Theorem~\ref{thm:ratio} feasibility is monotone, so binary search using the dual clone partition of Lemma~\ref{lem:partition} finds the smallest feasible candidate. The clone universe has at most \(n^2\) elements and the number of row classes is at most \(n\). The rank-query bound in that lemma gives, for example, \(O(n^6\log n)\) queries for the search. Rank queries for the generator matrix and its dual use ordinary Gaussian elimination and the dual-rank formula. This is polynomial in the explicitly represented finite-field input model with polynomial-time field arithmetic.

If the optimum is positive, the immediately preceding candidate is infeasible. Its failure cut has a density exceeding that candidate and at most the optimum. Since this cut density is itself a candidate, it equals the optimum. If the optimum is zero, every nonempty cut has density zero. A certificate consists of the matrix and such a cut. Its verification uses at most \(n+1\) original rank tests and polynomial-size binary data. Reducing the optimum fraction before construction gives the minimum row count.
\end{proof}

\section{Canonical contraction layers}
\begin{theorem}[Principal contraction layers]\label{thm:layers}
There is a canonical ordered partition \(E=D_1\sqcup\cdots\sqcup D_t\). Put \(R_1=E\), \(R_{i+1}=R_i\setminus D_i\), and
\[
 Q_i=(M|R_i)/R_{i+1},\quad n_i=|D_i|,\quad k_i=r(R_i)-r(R_{i+1}),\quad
 \lambda_i=k_i/n_i.
\]
Then \(\lambda_1=\tau(M)\), the \(\lambda_i\) are strictly decreasing, each \(Q_i\) is uniformly dense, and \(\tau(Q_i)=\lambda_i\). For \(P_j=\bigcup_{i\le j}D_i\),
\[
 f_M(P_j)=\sum_{i\le j}k_i.
\]
Every union of one basis of each \(Q_i\) is a basis of \(M\), and these are precisely the bases \(B\) for which \(|B\cap P_j|=f_M(P_j)\) for all \(j\).
\end{theorem}
\begin{proof}
For a nonempty residual set \(R\), put \(f_R(A)=r(R)-r(R\setminus A)\) for \(A\subseteq R\). This function is normalized and supermodular by submodularity of rank. Let \(\lambda\) be its maximum nonempty set density. If \(A,B\) maximize it, supermodularity and the upper bound \(f_R(U)\le\lambda|U|\), also valid for \(U=\varnothing\), force equality for \(A\cup B\) and \(A\cap B\). Thus the union of all maximizers is the unique largest maximizer \(D\). Remove \(D\) and repeat until no element remains. If \(B\ne\varnothing\) is contained in \(R\setminus D\), then
\[
 f_{R\setminus D}(B)=f_R(D\cup B)-f_R(D)\le\lambda|B|.
\]
Equality would contradict the choice of \(D\). Therefore the next maximum density is strictly smaller. A zero-density residual, if present, is entirely removed as one block.

The contraction rank formula gives, for \(U\subseteq D_i\),
\[
 r_{Q_i}(U)=r(R_{i+1}\cup U)-r(R_{i+1}).
\]
Thus \(k_i-r_{Q_i}(D_i\setminus U)=f_{R_i}(U)\le\lambda_i|U|\), proving the density assertion. Equivalently, \(r_{Q_i}(U)\ge (k_i/n_i)|U|\) for all \(U\subseteq D_i\), by taking complements. We use this rank inequality as the definition of uniform density, including the rank-zero case. Telescoping gives the prefix ranks. Starting from the last block and working backwards, a basis of \(R_{i+1}\) combined with a basis of \(Q_i\) is a basis of \(R_i\); this follows immediately from contraction rank or the basis-extension property. Conversely, prefix tightness implies that \(B\cap R_i\) is a basis of \(R_i\) for every \(i\), and hence that \(B\cap D_i\) is a basis of \(Q_i\).
\end{proof}
This is the principal partition in contraction order, equivalently the reversed density viewpoint obtained using the dual. For the general theory see \cite{fujishige,devriendt}. For a representable matroid the minor \(Q_i\) is represented by the columns in \(D_i\) projected modulo the span of columns in \(R_{i+1}\). Bases chosen backwards give a basis of the original column space adapted to its chain of subspaces; in these coordinates the generator matrix has a corresponding block triangular structure. This does not imply that the original code is a direct sum of codes on the blocks.

The construction in Theorem~\ref{thm:layers} can be performed in polynomial time. Indeed, find any maximizing cut by the certificate algorithm of Section~3 and remove it. If this cut is not the largest maximizing cut, the remainder of that largest maximizer has the same density in the new residual. Conversely, a same-density residual maximizing set adjoined to the cut is itself an original maximizer. If the residual has density zero, remove the entire residual as a final block. Thus repeating and merging consecutive equal-density blocks produces exactly the unique largest maximizing cut at each stage. The whole computation requires at most \(n\) uniform-ratio searches.

\section{Fair basis schedules and exact periods}
The least-majorized point of the matroid base polytope is classical: it is the unweighted lexicographically optimal polymatroid base of Fujishige~\cite{fujishige80}, and least majorization follows from Tamir~\cite{tamir95}; see also Frank and Murota~\cite{frankmurota}. We recall an elementary proof in this setting to derive the exact integral row period and compressed realization.
A basis schedule with \(b\) rows has average load \(x_e=b^{-1}|\{i:e\in B_i\}|\). Every such load obeys \(x(E)=k\) and \(x(A)\ge f_M(A)\). The same inequalities hold for a probability distribution on bases. For two vectors of equal total sum write \(x\succeq y\) when their decreasing rearrangements satisfy \(\sum_{\ell=1}^{j}x_\ell^\downarrow\ge\sum_{\ell=1}^{j} y_\ell^\downarrow\) for each \(j\).

\begin{theorem}[Fair load and minimum common period]\label{thm:fair}
In the notation of Theorem~\ref{thm:layers}, let \(x_e^*=\lambda_i\) for \(e\in D_i\). Then \(x^*\) is an attainable basis load, every basis load \(x\) majorizes \(x^*\), and equality of their decreasing rearrangements implies \(x=x^*\). In particular all symmetric convex functions of the loads are minimized by \(x^*\). Its minimum exact row period is
\begin{equation}\label{eq:L}
 L=\lcm_{1\le i\le t}\frac{n_i}{\gcd(n_i,k_i)}.
\end{equation}
All its possible row counts are the positive multiples of \(L\). A schedule of period \(L\) admits a compressed representation with at most \(n^2\) binary entries in local schedule matrices, together with the block partition and local periods.
\end{theorem}
\begin{proof}
Each \(Q_i\) has optimum uniform basis ratio \(k_i/n_i\). By Theorem~\ref{thm:ratio}, a schedule with local period \(b_i=n_i/\gcd(n_i,k_i)\) exists; the total weight ensures its rows are bases. Repeat these local schedules to their common period \(L\); form each global row by taking the union of the corresponding local bases. Theorem~\ref{thm:layers} gives a global basis every time. This proves attainment.

For every \(j\), the largest \(|P_j|\) entries of \(x\) have sum at least \(x(P_j)\ge f_M(P_j)=x^*(P_j)\). Between these breakpoints the prefix sum of \(x^\downarrow\) is concave, whereas that of \((x^*)^\downarrow\) is linear, proving majorization. If the sorted vectors coincide, equality at each strict layer breakpoint forces \(P_j\) to be the set of exactly the \(|P_j|\) largest entries (there is a strict load gap there). Hence the labelled vectors coincide, including the case of only one layer. The convex-function conclusion follows from the usual majorization inequality for symmetric convex functions.

An exact load \(x^*\) in \(b\) rows requires \(b\lambda_i\) integral for each \(i\), hence \(L\mid b\). Conversely repetition gives all such multiples. Also any schedule realizing \(x^*\) is prefix-tight row by row because the nonnegative integer deficits \(|B\cap P_j|-f_M(P_j)\) average to zero. This confirms that the local construction is not imposing an extraneous tightness condition. Store the local matrices of size \(b_i\times n_i\) instead of the full period, using \(\sum_i b_i n_i\le\sum_i n_i^2\le n^2\) bits; the partition and period indices require only polynomial extra storage. Row \(u\) is obtained by reading local row \(u\bmod b_i\) from each matrix. This produces \(n\) output bits using polynomial-time arithmetic in \(n\) and the bitlength of \(u\); it does not claim that listing \(L\) rows takes polynomial time.
\end{proof}
The maximum entry of \(x^*\) is \(\tau(M)\). In contrast to a uniform spanning schedule, the fair schedule uses only bases and may have different coordinate frequencies. If the original matroid is uniformly dense there is a single layer, and \(L=n/\gcd(n,k)\).

\begin{proposition}[Sharp size of the fair period]
Let \(g(n)\) be the largest least common multiple of the parts of an integer partition of \(n\) (Landau's function). Then \(L\le g(n)\), and equality is attainable by a linear code over every field. In particular there is no polynomial upper bound in \(n\) for the exact fair period.
\end{proposition}
\begin{proof}
Since \(b_i\mid n_i\), equation~\eqref{eq:L} gives \(L\mid\lcm_i n_i\le g(n)\). For any integer partition of \(n\) with parts \(d_i\), take a direct sum of rank-one repetition codes on those block lengths. In a block of length \(d\), the deficit is \(1\) if the whole block is removed and \(0\) otherwise. Its maximal density is \(1/d\). Maximization across the direct sum therefore removes complete blocks of the smallest length, merging equal lengths. Each resulting layer has density \(1/d\) and reduced denominator \(d\). Thus \(L=\lcm_i d_i\) and a maximizing integer partition attains \(g(n)\).

For superpolynomial growth take the first \(m\) primes as the block lengths. Bertrand's postulate gives \(p_i\le 2^i\), hence \(n\le 2^{m+1}\), while \(L=\prod_i p_i\ge m!\). For every fixed \(c\), the ratio \(m!/2^{c(m+1)}\) tends to infinity, as follows for example by bounding the last \(\lfloor m/2\rfloor\) factors below by \(m/2\). Thus the exact period can exceed any fixed polynomial in \(n\), despite the compressed representation. The sharp upper envelope \(g(n)\) is nondecreasing, since one may append parts of size one; we only need unbounded superpolynomial growth along the exhibited sequence.
\end{proof}

\begin{example}
Let \(M=U_{1,2}\oplus U_{1,3}\) on blocks \(\{1,2\}\) and \(\{3,4,5\}\). Then \(k/n=2/5\) but \(\tau(M)=1/2\). Two spanning rows of constant weight one are \(\{1,3,4\}\) and \(\{2,5\}\); hence the optimal uniform ratio has period two. The fair basis load is \((1/2,1/2,1/3,1/3,1/3)\) of period six. A basis schedule of this period results by pairing the alternating choices on the first block with the cyclic choices on the second. The example distinguishes the two optimization tasks.
\end{example}

\section{Mixed PIR matrices and tight-cut decomposition}
\begin{theorem}[Mixed matrix criterion]\label{thm:mixed}
Let \(C,D\) be linear codes of length \(n\) and dimensions \(k>0\) and \(h<n\), respectively. In Protocol~3 of \cite{kumar19}, \(D=C\star C_{\mathrm{query}}\), where \(C_{\mathrm{query}}\) is a query code and \(\star\) denotes the linear span of coordinatewise products. Let \(M,N\) be the column matroids of \(C,D\), respectively. A binary matrix with \(k\) rows that are information sets of \(D\), \(n-h\) rows that are information sets of \(C\), and constant column weight \(k\) exists precisely when
\begin{equation}\label{eq:mixed}
 k|A|\le k r_N(A)+(n-h)r_M(A)\qquad(A\subseteq E).
\end{equation}
If \(g=\gcd(k,n-h)\), the identical condition is equivalent to the existence of a reduced matrix with \(k/g\) rows of \(N\)-bases, \((n-h)/g\) rows of \(M\)-bases and column weight \(k/g\). A matrix or a violating cut is obtainable in polynomial time for explicit generator matrices.
\end{theorem}
\begin{proof}
Apply Theorem~\ref{thm:quota} with \(k\) copies of \(N\), then \(n-h\) copies of \(M\), and \(q_e=k\). The prescribed total is \(kn=kh+(n-h)k\), so all independent rows are bases. The clone universe has size \(kn\le n^2\) and there are at most \(2n\) rows. For the reduced counts, divide the cut inequalities and total quota by \(g\) and apply the same theorem with the reduced numbers of copies. Conversely, repeat a reduced matrix \(g\) times. These counts are the least positive integers in this row-type proportion. The rank-query and finite-field complexity bounds follow directly from the partition algorithm. Given generators for the input codes, a generator of their Schur product is obtained by row-reducing the coordinatewise products of pairs of generator rows.
\end{proof}
The unreduced criterion concerns the mixed matrix requirement (Definition~14 in \cite{kumar19}); the reduced counts give the corresponding minimum proportional schedule for the colluding-node setting. It does not replace the other assumptions of the associated retrieval protocol, prove its privacy independently, or imply capacity for unrestricted protocols.

\begin{theorem}[Tight-cut product decomposition]\label{thm:tight}
Suppose the independent quota conditions of Theorem~\ref{thm:quota} hold and \(q(E)=\sum_i r_i(E)\). Call a subset \(A\) tight if \(q(A)=\sum_i r_i(A)\). Tight sets are closed under union and intersection. Given any tight chain
\[
 \varnothing=A_0\subsetneq A_1\subsetneq\cdots\subsetneq A_t=E,
\]
let \(F_j=A_j\setminus A_{j-1}\) and \(M_{i,j}=(M_i|A_j)/A_{j-1}\). Then the feasible exact-quota basis schedules on \(E\) are precisely the unions, row by row, of independently chosen feasible exact-quota basis schedules on each \(F_j\) for the minor family \((M_{i,j})_i\) with quotas \(q_e\), \(e\in F_j\).
\end{theorem}
\begin{proof}
The slack \(g(A)=\sum_i r_i(A)-q(A)\) is nonnegative, normalized and submodular. If \(g(A)=g(B)=0\), both \(g(A\cup B)\) and \(g(A\cap B)\) must vanish. For a feasible row schedule \(B_i\), each \(|B_i\cap A|\le r_i(A)\); tightness of \(A\) means their sums are equal, so all these inequalities are equalities. Thus \(B_i\cap A_j\) is a basis of \(M_i|A_j\), and its increment is a basis of \(M_{i,j}\).

For \(U\subseteq F_j\), the original cut inequality applied to \(A_{j-1}\cup U\), less the tight equality at \(A_{j-1}\), gives
\[
 q(U)\le\sum_i\bigl(r_i(A_{j-1}\cup U)-r_i(A_{j-1})\bigr)
       =\sum_i r_{M_{i,j}}(U).
\]
Equality at \(U=F_j\) follows from tightness of \(A_j\). Hence local schedules are feasible. Conversely, combine their rows along the chain by the contraction basis-extension property: a basis of \(M_i|A_{j-1}\) extended by a basis of \(M_{i,j}\) is a basis of \(M_i|A_j\). Quotas are respected since blocks are disjoint. The restriction and union constructions are inverse.
\end{proof}
The product description applies to Theorem~\ref{thm:mixed}; it can separate the mixed scheduling problem into smaller matroid problems whenever tight cuts are present. It does not assert such a factorization for overlapping row-specific quotas or other cardinality constraints.

\section{Reproduction and scope}
The proofs above are finite matroid arguments. Two accompanying exact-control scripts provide independent small-instance regression checks on the quota statements, ratio and principal-layer computations. They enumerate binary representable matroid profiles of order at most five in the tested rank ranges, compare feasibility with explicit basis or subset searches, and check mixed cuts and contraction identities. These controls are supplemental; the article's proofs do not rely on code or on access to a private repository. Finite tests are not the justification of the global theorems.

The ratio and density statements are deductions of classical matroid partition and uniform-density machinery; likewise the canonical principal partition and least-majorized load are classical. Our scope is the exact matrix feasibility questions, optimal integral scheduling and compression consequences, and mixed quota decomposition. No priority claim or general retrieval-capacity identification is made.

\section*{Disclosure}
This manuscript was developed with AI assistance, including mathematical drafting and internal computational checks. It has not undergone independent human peer review. The computations supplement, rather than replace, the mathematical proofs.

\end{document}